\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue!50!black]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\hypersetup{pdftitle={Power-coordinate monotonicity for CLIMB caches},pdfauthor={Christopher D. Long}}
\title{Power-coordinate monotonicity for CLIMB caches}
\author{Christopher D. Long}
\date{3 January 2027}
\begin{document}
\maketitle
\begin{abstract}
We study the stationary hit probability of the CLIMB cache under independent requests. Interpolating from uniformity in power coordinates gives strict increase for every exponent in $[0,1]$ through capacity ten, with no restriction on catalogue size. For catalogues with at most three strength levels we prove strict increase at every capacity for all nonnegative exponents. A recursive bound for weighted matchings gives an additional all-capacity result when the strength ratio is bounded. We prove corresponding stochastic comparisons for the occupied set. For every exponent above one the sufficient conditional derivative inequality fails already at capacity three. Unrestricted hit monotonicity remains open.
\end{abstract}

\newcommand{\limitC}{10}
\section{The cache and the paths}
A CLIMB cache keeps $C$ of $N$ items in ranked slots. A request for a cached item promotes it by swapping it with the next higher rank, unless it is already at the top. A miss replaces the item at rank one. The request probabilities are fixed for the duration of each stationary experiment. We vary these probabilities between experiments and ask whether increasing their concentration improves the hit probability.

Ordinary majorization does not suffice for this comparison \cite[Section~IX]{vm}. A more specific question of Vanichpun \cite[Conjecture~8.9]{van} asks for monotonicity along the Zipf family. Earlier results \cite{long} include monotonicity along paths that raise the smallest strengths together, and individual log-gap inequalities through capacity five. Here the direction is prescribed by one exponent. We combine the resolvent and three-level arguments of \cite{res,three} with the interpolation, width estimate and obstruction of \cite{power}. We give the proofs together and specify the finite computations needed for the capacity bound.

Let $y$ be positive on $N$ items. Assign ranks $1,\ldots,C$ injectively,
with probability proportional to $\prod_i y_i^{B_i}$, using rank zero
for absent items. This is the stationary CLIMB law \cite{long}. Indeed a swap or replacement changes the weight by the ratio of forward to reverse request probabilities. Detailed balance follows, and adjacent swaps and replacements connect all states.
Write $S$ for the occupied set, $q_i=y_i/\sum_j y_j$ and
$H=\E\sum_{i\in S}q_i$. An upward replacement exchanges one occupied item for an unoccupied item of greater strength. We fix an arbitrary order within ties. If an observable is assumed increasing only for strict strength improvements, first average it over permutations within tied classes. This preserves its expectation at every parameter by symmetry, preserves monotonicity for strict improvements and makes it constant under replacements within a tie. For a positive nonconstant vector $p$ and $s\ge0$ use
\[
 y_i(\theta)=\big(1-\theta+\theta p_i^s\big)^{1/s}\quad(s>0),
 \qquad y_i(\theta)=p_i^\theta\quad(s=0),\qquad 0\le\theta\le1.
\]
Write $f_s(y)=(1-y^{-s})/s$, with $f_0(y)=\log y$.
Given $S$, let $Q_s=\E[\sum_{i\in S}B_i f_s(y_i)\mid S]$.
The conditional problem asks for $\partial_{\log y_i}Q_s\ge0$ on
every fixed occupied set.

\begin{theorem}\label{main}
For $1\le C<N$ the hit derivative $dH/d\theta$ is strictly positive at every
$0<\theta\le1$ in each of the following ranges.
\begin{enumerate}
\item $0\le s\le1$ and $C\le10$, for every $p$.
\item $s\ge0$ and $p$ has at most three distinct entries.
\item $s\ge0$ and, with $b=\log(\max p_i/\min p_i)$,
\[
 (C-1)\frac{e^{sb}-1}{s}\le3 .
\]
At zero use $(C-1)b\le3$. The test also applies pointwise with the
current width.
\end{enumerate}
In each range, the expectation of every fixed occupied-set observable
increasing under upward replacements is nondecreasing along the path.
The first and third assertions hold at the level of the strict
conditional inequality. The second uses finite replacements.
\end{theorem}
For the entire interval $[0,1]$, the third test needs only
$\max p_i/\min p_i\le 1+3/(C-1)$ when $C>1$.
Indeed $(e^{sb}-1)/s=\int_0^b e^{st}\,dt$ increases with $s$. For $s=0$ one can take $p_i=i^{-\beta}$ for any $\beta>0$ and differentiate at $\theta=1$. This gives the Zipf comparison for arbitrary positive exponents through capacity ten. The prior common width bound for the endpoints was $b\le11/(5C)$ \cite{groups}. The finite certificate is used only for the first assertion. The other two proofs are analytic.

\section{From ranks to hits}
We first establish the association property used for two different subset laws below. A polynomial with real coefficients is real stable if it does not vanish when all variables have strictly positive imaginary parts. A subset law is strongly Rayleigh if its multiaffine probability generating polynomial is real stable. A homogeneous law selects a fixed number of items.
\begin{lemma}\label{gale}
For a homogeneous strongly Rayleigh subset law, functions increasing
under replacement of an element by a higher one have nonnegative
covariance. This applies to the occupied set of every positive weighted
injection.
\end{lemma}
\begin{proof}
Condition on whether the largest label is present and induct on the
ground set. The two conditional laws remain homogeneous strongly
Rayleigh. Negative association \cite[Theorem 4.9]{BBL} says that the
remaining set given presence is stochastically contained in the set
given absence. In an inclusion coupling the sizes differ by one.
Restoring the largest element replaces one smaller label by the largest,
so both conditional means increase. Total covariance proves the claim.
Degenerate splits simply remove a label. For injections, give each rank $r$ a variable $w_r$. The coefficient of $\prod_r w_r$ in
\[
 \prod_i\left(z_i+\sum_{r=1}^C y_i^r w_r\right)
\]
generates the vacant set up to normalization. The product is stable and coefficient extraction preserves stability here by differentiation and real specialization \cite[Proposition~3.1]{BBL}. Taking complements preserves stability since $\prod_i z_i P(1/z_1,\ldots,1/z_N)$ is nonvanishing in the upper half-planes by conjugation.
\end{proof}
\paragraph{Transfer to hits.}
The log velocity for $\theta>0$ is $f_s(y_i)/\theta$.
Put $u_i=\Pr(i\in S)$ and $h(S)=\sum_{i\in S}q_i$. Differentiation gives
\[
 \theta H'=\Cov_{i\sim q}(u_i,f_s(y_i))+\Cov_S(h(S),Q_s).
\]
The second term is nonnegative
if $Q_s$ increases under upward replacement, by Lemma~\ref{gale}. To see the first sign explicitly, the difference between the inclusion probabilities of two items is a sum over placements containing just one. Pairing replacements gives a positive difference whenever the first strength is larger, since every occupied rank is positive. The covariance then has a strictly positive pair in its independent-copy expansion.
For a fixed increasing observable the derivative times $\theta$ is its covariance with $Q_s$. At $\theta=0$ use continuity with the fixed order determined by $p$. Integrating the conditional derivative along the replaced coordinate suffices when a derivative bound holds throughout the catalogue interval. Current widths never exceed the terminal width.
For three levels, subtract the middle score and use Theorem~\ref{score} below, since $a\mapsto f_s(e^a)$ is increasing and concave. Low-to-high replacements factor through the middle. Two levels follow by introducing an unused intermediate level. Subtracting a common score changes the conditional expectation by a constant because the sum of ranks is fixed.

\section{One inequality on a fixed occupied set}
Set $n=C$ and label the selected items $0,\ldots,n-1$. Given the set,
$B$ runs through the permutations of $1,\ldots,n$ with weights
$w(B)=\prod_i y_i^{B_i}$ and normalizer $Z=\sum_B w(B)$.
Tag item zero, put $z=y_0$, $m=\E B_0$, $V_i=\Cov(B_0,B_i)$, and note
$\sum_i V_i=0$. For a differentiable score $f$,
\begin{equation}\label{der}
 \partial_{\log z}\E\sum_iB_if(y_i)
 =mz f'(z)+\sum_i V_i\big(f(y_i)-f(z)\big).
\end{equation}
The derivative includes the explicit dependence of the score on the tag.
Define the resolvent expression
\[
 D(u)=m+\sum_{i\ne0}V_i\frac{y_i-z}{(1-u)z+u y_i},\qquad 0\le u\le1 .
\]
The elementary integral of each fraction is $\log(y_i/z)$, and its value
at one is $1-z/y_i$. Thus \eqref{der} for $\log y$ is $\int_0^1 D(u)\,du$,
and for $-1/y$ it is $D(1)/z$.

\begin{proposition}\label{res}
Let $A,B$ be independent copies of the conditional rank permutation.
Locally in this proposition and its finite proof, set $s=A_0+B_0$ (a rank sum, distinct from the path exponent) and $b_s=1+\mathbf 1_{\{s\le3\}}$. For $1\le n\le\limitC$
and arbitrary positive $y$,
\begin{equation}\label{target}
 R(u):=D(u)+\tfrac12(1-2u)\E b_s\ \ge 0\qquad(0\le u\le1).
\end{equation}
\end{proposition}
\section{Integrating the finite certificate}
For a tag of strength $z$ and rank $R$, set $m=\E R$ and
$V_j=\Cov(R,B_j)$, all conditional on $S$. Then
\[
 z^s\partial_{\log z} Q_s=m+\sum_j V_j f_s(y_j/z).
\]
For $0\le s<1$ take $U\sim\mathrm{Beta}(1+s,1-s)$ and for $s=1$
take $U=1$. For $r>0$,
\[
 f_s(r)=\E\frac{r-1}{1+U(r-1)}.
\]
Indeed the derivative in $r$ of the right side is $r^{-1-s}$
by substituting $v=ru/(1-u+ru)$ in the beta integral. Both sides
vanish at one. The endpoint is direct.
Write $D(u)=m+\sum_j V_j(y_j-z)/(z+u(y_j-z))$.
Proposition~\ref{res} gives, through ten,
\[
 D(u)\ge (2u-1)K/2,\qquad
 K=1+\Pr(R+R'\le3)
\]
for an independent copy $R'$. Since $2\E U-1=s$, integration gives
$z^s\partial_{\log z}Q_s\ge sK/2$. At zero strictness follows
by continuity of the nonnegative remainder and its strict positivity
at $u=1$ if $D(1)>K/2$. More generally the remainder cannot vanish
identically: $D$ is a rational function bounded at infinity, whereas
the affine lower bound has nonzero slope. This also handles equality
at the endpoint. For $C=1$ the derivative after scaling is one.

This proves the first part of Theorem~\ref{main} subject to the finite calculation below. We now return to the rank-sum notation of Proposition~\ref{res}. For $n=1$ the corrected expression is $2(1-u)$. For larger $n$ the extra weight on $(1,1),(1,2),(2,1)$ is part of the certificate.

\section{The finite proof of Proposition~\ref{res}}
For $0\le u<1$ write $v=u/[z(1-u)]$ and clear positive factors to obtain
\[
 P=2z(1+vz) Z^2\prod_{i\ne0}(1+v y_i)\,R(u).
\]
Write $a=A_0$, $b=B_0$, $d=a-b$, and $d_i=A_i-B_i$. Since
$2V_i=\E[d d_i]$ and $2m=\E s$, the summand of $P$ for $(A,B)$,
after factoring out $w(A)w(B)$, is
\begin{align*}
 &z\big[(s+b_s)+(s-b_s)vz\big]\prod_{i\ne0}(1+v y_i)\\
 &\qquad{}+ d(1+vz)^2\sum_{i\ne0}d_i(y_i-z)
                  \prod_{j\ne0,i}(1+v y_j).
\end{align*}
Fix $a,b$, put the other $A$-ranks in increasing order, and enumerate all
orders of the other $B$-ranks. Simultaneous permutations of the $n-1$
other labels will be restored by averaging. For $T\subseteq\{1,\ldots,n-1\}$
put $k=|T|$, $h=\sum_{i\in T}d_i$, and
$\lambda=\operatorname{sort}_{\downarrow}(A_i+B_i+\mathbf1_{i\in T})_{i\ne0}$.
Let $M_\lambda$ be the average of the monomial over all permutations of
the untagged variables, with repetitions counted. The four contributions
to $P/(n-1)!$ multiplying $M_\lambda$ are
\begin{center}
\begin{tabular}{ccc}
\toprule
Power of $v$ & Power of $z$ & Coefficient \\
\midrule
$k-1$ & $s$ & $dh$ \\
$k$ & $s+1$ & $s+b_s+d(3h+d)$ \\
$k+1$ & $s+2$ & $s-b_s+d(3h+2d)$ \\
$k+2$ & $s+3$ & $d(h+d)$ \\
\bottomrule
\end{tabular}
\end{center}
Indeed the covariance part before multiplying by $d(1+vz)^2 z^s$
contributes $h v^{k-1}+(h+d)zv^k$, since $\sum_{i\ne0}d_i=-d$.
The first row vanishes for $k=0$ and the last for $k=n-1$.

\paragraph{Exact sign test.}
For each fixed pair of powers of $v,z$, aggregate the table into $c_\lambda$.
A directed edge from $\lambda$ to $\mu$ transfers one unit from a part to a
part smaller by at least two, preserving decreasing order. Then
$M_\lambda\ge M_\mu$. Indeed pairing the two variables $x,y$ in the
average reduces the difference for parts $r\ge t+2$ to a nonnegative
multiple of $(xy)^t(x-y)(x^{r-t-1}-y^{r-t-1})$.
Find nonnegative integer flows $F_{\lambda\mu}$ leaving balances
$L_\lambda=c_\lambda-\sum_\mu F_{\lambda\mu}+\sum_\nu F_{\nu\lambda}\ge0$.
The identity
\[
 \sum c_\lambda M_\lambda=\sum L_\lambda M_\lambda+
 \sum F_{\lambda\mu}(M_\lambda-M_\mu)
\]
proves the sign on the whole positive orthant. Thus $P\ge0$ and
continuity supplies $u=1$.

\section{Certificate record and scope}
The table gives counts of aggregated triples (power of $v$, power of $z$,
partition), before transfers. The last column gives total unsatisfied
negative demand after integral flow.
\begin{center}
\begin{tabular}{rrrr}
\toprule
$n$ & Nonzero & Negative & Deficit\\
\midrule
2&8&0&0\\
3&46&3&0\\
4&272&24&0\\
5&1,594&159&0\\
6&9,592&1,074&0\\
7&58,512&6,963&0\\
8&362,719&43,693&0\\
9&2,272,295&272,264&0\\
10&14,363,666&1,686,564&0\\
\bottomrule
\end{tabular}
\end{center}
The accompanying \texttt{check.cpp} constructs the coefficients and solves
one flow problem per pair of powers, connecting a source to positive
coefficients and deficits to a sink. After solving it also checks the
prefix sums on transfer edges and recomputes every remaining balance
from the transfers. No floating-point tolerance is used.

For speed, matchings at fixed $s$ with the same sorted unshifted
exponents are combined. The required statistics are the count, the sum
of $d^2$ and each sum of $d d_i$ in sorted order. Ties in that order do
not matter because all subsets are enumerated. Interchanging the two
replicas preserves these statistics after relabelling. There are
$n\,n!\,2^{n-1}$ uncompressed contributions to the four-row table.
For $n\le10$ this is below $2\cdot10^{10}$, and every individual entry
has magnitude below $4000$ since $|d|\le9$ and $|h|\le81$.
The total absolute mass is below $3.2\cdot10^{14}$, within signed 64-bit
range. A separate Python check evaluates the defining covariance at one
point per capacity. It checks the implementation independently of the
coefficient derivation and is not used to infer a global sign.

\paragraph{Reproduction.}
The \href{https://github.com/long-mathematics/climb-cache-monotonicity/tree/dac26e4a2115924c93ce40b265521269e4a68584/research/radial-paths/resolvent}{versioned certificate directory} contains the complete C++17 source, replay script, expected logs and two Python cross-checks. Run \texttt{sh replay.sh 10} there with assertions enabled. Each capacity must have zero failures. The independent permutation calculation recovers the point evaluation at every tested capacity, and a literal expansion checks the first two count columns through six. The modular fingerprint is diagnostic. The sign argument uses the integer balances.

\section{Three strength levels}
Fix the occupied set $S$ of size $n=C$. After common rescaling, denote
the low, middle and high strengths by $e^{-b},1,e^a$, where $a,b>0$.
A level may be missing. Let $A,D\subseteq[n]$ be the ranks carrying
high and low items, respectively, with sizes $h,l$. Define
\[
 U=\sum_{r\in A}r,\qquad V=\sum_{r\in D}r.
\]
The induced law on disjoint pairs $(A,D)$ has weight
$\exp(aU-bV)$ because all label multiplicities cancel. Use $\E_{h,l}$
for expectation under this law.

\begin{theorem}\label{score}
For $\alpha,\gamma>0$ with $\alpha/a\le\gamma/b$, put
$F(h,l)=\E_{h,l}(\alpha U-\gamma V)$. Whenever $h+l<n$,
\[
 F(h+1,l)-F(h,l)\ge\alpha,\qquad
 F(h,l)-F(h,l+1)\ge\gamma/2 .
\]
\end{theorem}
\noindent
These bounds apply to any score that is increasing and concave as a
function of log strength, after its middle value is subtracted.

\subsection{A bound for truncated geometric variables}

\begin{lemma}\label{geom}
Let $g=(g_1,\ldots,g_m)$ have probability proportional to
$\exp(-\sum_j\lambda_j g_j)$ on nonnegative integer vectors with
$\sum_jg_j\le h$, where $h\ge0$ is an integer and $\lambda_j>0$.
Write $\mu_j=\E g_j$. Then
\[
 \mu_j\le(e^{\lambda_j}-1)^{-1},\qquad
 \Var g_j\le\mu_j(1+\mu_j),\qquad
 \Cov(g_j,g_k)\le0\quad(j\ne k).
\]
In particular, for $\Phi(\lambda)=\sum_j\lambda_j(1+\mu_j)$,
\begin{equation}\label{half}
 \frac{\partial\Phi}{\partial\lambda_j}>\frac12 .
\end{equation}
\end{lemma}
\begin{proof}
For any subset of coordinates let $Z(t)$ denote its total weight at
sum at most $t$, with $Z(t)=0$ for $t<0$. This sequence is log-concave.
Indeed it is the convolution of the coordinate geometric sequences with
the indicator of the nonnegative integers. For completeness, for each
such sequence $c$, the matrix $(c_{i-j})_{i,j\ge0}$ has nonnegative
minors of order two by decreasing consecutive ratios and interval
support. Products preserve this property by Cauchy--Binet, and products
of the matrices implement convolution. Finite leading submatrices suffice.

The $j$th marginal is proportional at $s$ to
$e^{-\lambda_j s}Z_{-j}(h-s)$, where the subscript omits $j$.
Its consecutive ratios decrease and are bounded by $e^{-\lambda_j}$.
Writing $T_s=\Pr(g_j\ge s)$, the ratios $T_{s+1}/T_s$ are tail
averages of those same mass ratios, hence decrease and satisfy the same
bound. This proves the mean bound and gives $T_{s+t}\le T_sT_t$. Therefore
\[
 \tfrac12\E[g_j(g_j-1)]=\sum_{s,t\ge1}T_{s+t}\le\mu_j^2,
\]
which proves the variance bound.

For a fixed coordinate $k$ the mean is nondecreasing in the budget $h$.
The likelihood ratio for budgets $h+1$ and $h$ is proportional on
the old support to $Z_{-k}(h+1-s)/Z_{-k}(h-s)$, increasing in $s$,
with any extra mass at the top. This applies also after omitting $j$.
Conditioning on $g_j=s$ leaves budget $h-s$, so the conditional mean of
$g_k$ decreases in $s$. This proves the covariance sign.

Finally, $\partial_j\mu_k=-\Cov(g_j,g_k)$, whence
\[
 \partial_j\Phi\ge1+\mu_j-\lambda_j\mu_j(1+\mu_j)>\tfrac12.
\]
For $\mu_j>0$ use $\lambda_j\le\log(1+1/\mu_j)$ and the strict trapezoid
bound $\int_{\mu}^{\mu+1}dt/t<(1/\mu+1/(\mu+1))/2$. At zero mean
the derivative is one.
\end{proof}

\subsection{Coupling the words after deletion}
Read ranks in increasing order. Erase the $h$ high letters, leaving
$m=n-h$ letters. Let $T\subseteq[m]$ be the positions of the low letters
in this shorter word. For $1\le j\le m$ put
$t_j(T)=|T\cap\{j,\ldots,m\}|$.

\begin{lemma}\label{couple}
At fixed $h$, the two laws with $l$ and $l+1$ low letters have a coupling
such that $t_j(T')\ge t_j(T)$ for every $j$. In particular $t_1$ grows
by one. In the original ranks one can simultaneously have $D\subset D'$.
At fixed $l$ the laws at $h$ and $h+1$ likewise admit $A\subset A'$.
\end{lemma}
\begin{proof}
For fixed $h$ the unnormalized generating polynomial of $D$, allowing
all its sizes, is
\[
 [w^h]\prod_{r=1}^n(1+e^{ar}w+e^{-br}z_r).
\]
It is real stable. Each factor has positive imaginary part when all
variables are in the upper half-plane, and differentiation and
specialization at zero preserve stability here. The size comparison of \cite[Theorem~4.19]{BBL} gives stochastic inclusion
between consecutive size conditionings. Hence we can couple
$D'=D\cup\{r\}$. Throughout, finite stochastic inclusion gives a coupling
by the weighted Hall criterion: for any family on the smaller side,
its upward closure has at least its mass on the larger side.
Interchanging the roles gives the assertion about $A$.

Given $D$, the high set is a weighted $h$-subset of $D^c$ with product
weights $e^{ai}$. Given $D'$ it has the same law with $r$ forbidden.
If $r\notin A$, take $A'=A$. Otherwise $A\setminus\{r\}$ is a weighted
$(h-1)$-subset on $(D')^c$. Couple it by inclusion to a weighted
$h$-subset $A'$ there, again by \cite[Theorem~4.19]{BBL} applied to
$\prod_{i\in(D')^c}(1+e^{ai}z_i)$. In either branch the second high set
has the required law.

In the first branch a middle letter becomes low. In the second branch
the shorter word loses one middle letter and gains one low letter,
possibly elsewhere. Deleting a middle letter cannot reduce the number
of lows in any fixed-length suffix that still fits. Inserting a low
cannot reduce it either. The full length is handled by the count.
\end{proof}

\subsection{Proof of the score comparison}
\paragraph{Adding a low letter.}
First use $\alpha=a,\gamma=b$. Conditional on $T$, let $g_j$ count
erased high letters immediately before the $j$th surviving letter,
after the preceding survivor if any. The last $h-\sum g_j$ high
letters follow all survivors. The surviving ranks are
$r_i=\sum_{j\le i}(1+g_j)$. Write $K=n(n+1)/2$. Subtracting the
log weight from the all-high log weight gives
\begin{align*}
 aK-(aU-bV)
 &=\sum_{i=1}^m(a+b\mathbf1_{i\in T})r_i
 =\sum_{j=1}^m\lambda_j(T)(1+g_j),\\
 \lambda_j(T)&=a(m-j+1)+b\,t_j(T).
\end{align*}
Each gap vector specifies exactly one word. Hence the conditional
expected cost is precisely $\Phi(\lambda(T))$ of Lemma~\ref{geom}.
Under Lemma~\ref{couple} every parameter increases weakly and the
first increases by $b$. Integration of \eqref{half} gives
\[
 b\,\Delta\E V-a\,\Delta\E U\ge b/2,
\]
where $\Delta$ is the change from $l$ to $l+1$. Also
$\Delta\E V\ge1$ by inclusion. Thus, with $c=\alpha/a$,
\[
 \gamma\Delta\E V-\alpha\Delta\E U
 \ge cb/2+(\gamma-cb)\ge\gamma/2 .
\]

\paragraph{Adding a high letter.}
At fixed $l$, inclusion gives $\Delta\E U\ge1$ as $h$ grows by one.
We show that $\Delta\E V\le0$. The new law of $D$ relative to the old
is proportional to
\[
 L(D)=\frac{e_{h+1}((e^{ar})_{r\notin D})}
 {e_h((e^{ar})_{r\notin D})},
\]
where $e_k$ is elementary symmetric. The ratio is increasing in each
argument: the derivative has numerator $e_h^2-e_{h-1}e_{h+1}\ge0$
on the remaining arguments, by log-concavity of the coefficients
of $\prod_i(1+x_i t)$, with $e_{-1}=0$. Hence $L$ decreases when
a low rank is replaced by a higher one.

The old $D$ law is homogeneous strongly Rayleigh. Indeed condition the
law in Lemma~\ref{couple} on size $l$ using \cite[Corollary 4.18]{BBL}.
By Lemma~\ref{gale}, $V$ and $-L$
have nonnegative covariance. Tilting by $L$ therefore decreases $\E V$.
This proves Theorem~\ref{score}.

\section{A convex bound for moving a coordinate}
\begin{lemma}\label{move}
Match two lists of equal size with entries $g_i,x_j\in[0,1]$.
A bijection $\pi$ has weight
$\exp(\sum_i a(g_i)x_{\pi(i)})$, with $0\le a'\le3$.
Put $F=\E\sum_i g_i x_{\pi(i)}$. For any one coordinate $v$ of
either list,
\[
 -d(1-v)\le \partial_v F\le1+d(v),\qquad
 d(t)=\frac{(3(t+1/5)-1)_+^2}{12(t+1/5)}.
\]
\end{lemma}
\begin{proof}
For $q>0$ the convex function
$e(q)=\max_{0\le p\le1}\{qp(1-p)-p\}=(q-1)_+^2/(4q)$
gives $d(t)=e(3(t+1/5))$. Crucially,
\[
 \int_0^1 d(t)\,dt=
 \frac{(18/5)^2/2-36/5+3/2+\log(18/5)}{12}<1/5,
\]
using $\log(18/5)<3/2$.

Induct on the list size, starting with a single pair. Let $W$ be
the partner value of $v$, $p=\E W$, and $T(w)$ the conditional
mean of the score given this partner. Labels remain distinct even
at equal values. For $w'>w$, the minor with partner $w'$ retains
$w$ in place of $w'$. Relabel this one slot and integrate the
induction bounds. Including the direct term $v(w'-w)$ gives
\[
 -(1-v)-1/5\le T(w')-T(w)\le v+1/5.
\]
Indeed the lower bound before relaxation is
$-(1-v)(w'-w)-\int_w^{w'}d(t)\,dt$ and the upper uses
$v(w'-w)+\int_w^{w'}d(1-t)\,dt$.

Differentiation gives $\partial_v F=p+\Cov(L(W),T(W))$,
where $L(w)=a(w)$ for a moving $x$ and $L(w)=a'(v)w$ for
a moving $g$. Both are increasing with Lipschitz constant at most
three. For an independent copy $W'$,
$\E|W-W'|/2\le p(1-p)$ since $|w-w'|\le w+w'-2ww'$.
The pair formula bounds the covariance below by
$-3(1-v+1/5)p(1-p)$ and above by $3(v+1/5)p(1-p)$.
Using $e$ at $p$ and $1-p$ proves both inequalities.
\end{proof}

\begin{lemma}\label{variance}
For the conditional rank $R$ of a tag on $n\ge2$ items,
$\Var R\le(2/9)(n-1)\E R$.
\end{lemma}
\begin{proof}
The permanent argument in \cite[Section 6]{groups} gives log-concavity
of the rank law. Briefly, for consecutive columns $u,v,w$ of untagged
weights, $v=\sqrt{uw}$ entrywise. Fix the other columns in the
permanent to obtain a bilinear form $B$. The permanent
Alexandrov--Fenchel inequality gives $B(u,u)B(w,w)\le B(u,w)^2$.
This also follows by taking directional derivatives of the product
of variables along the fixed columns, which preserves real stability, and restricting the quadratic to the line $u+tw$. Indeed, for a positive direction $c$, differentiating $P(x+tc)$ in $t$ at zero preserves stability by \cite[Proposition~3.1]{BBL}. After the fixed derivatives the quadratic is proportional to $B(x,x)$. Since $w$ is positive the restricted polynomial has only real roots, giving the asserted discriminant inequality.
Cauchy--Schwarz gives $B(v,w)^2\le B(u,w)B(w,w)$ and
$B(u,v)^2\le B(u,u)B(u,w)$. Multiplying proves log-concavity
for the three hole weights, and the tag factors are geometric.
For $n=2$ there is no interior index.

At fixed mean a geometric law on $1,\dots,n$ has at least as large
variance: the actual minus geometric masses have signs $-,+,-$
by log-concavity and matching moments. Multiply by a monic quadratic
with roots at the two sign changes and sum. The equal case is immediate.
The matching parameter exists by continuous strict variation of the mean.
Reflect the geometric law if necessary to decrease its mean. Write its
weights as $e^{-tj/n}$ for $t\ge0$ and denote its variable by $J$.

For $2\le n\le6$, write $X=e^{t/n}-1$. After clearing denominators
the desired inequality amounts to nonnegativity of
\[
 \sum_{i,j=0}^{n-1}[4(n-1)(i+1)-9(i-j)^2](1+X)^{2n-2-i-j}.
\]
The minima of its coefficients in ascending size order are
$2,8,12,16,20$, by binomial expansion.
For $n\ge7$ take a density proportional to $e^{-tx}$ on $[0,1]$.
Its mean and variance are
\[
 m(t)=1/t-1/(e^t-1),\qquad v(t)=1/t^2-1/(4\sinh^2(t/2)),
\]
with continuous limits. Splitting into $n$ equal cells gives independent
cell index $J$ and within-cell fraction, so
$\E J=nm(t)+1-m(t/n)$ and $\Var J=n^2v(t)-v(t/n)$.
Here $v\le1/12$: differentiating reduces decrease to
$\sinh^3 x\ge x^3\cosh x$ for $x\ge0$. The logarithmic derivative
test reduces this to $x(3+2\sinh^2 x)\ge3\sinh x\cosh x$,
whose difference has derivative $4\sinh x(x\cosh x-\sinh x)\ge0$.

For $0\le t\le1$, $m'=-v$ gives $m(t)\ge5/12$, and
$n^2/12\le(2/9)(n-1)(5n/12+1/2)$.
For $t\ge1$, $m(t)\le m(1)<3/7$, so $(n-1)(1-m(t/n))\ge(n-1)/2\ge 3n/7\ge nm(t)$. Hence
$(n-1)\E J\ge n^2m(t)$. Finally $v(t)\le(2/9)m(t)$:
the coefficient of $t^j/j!$ after multiplying the difference
$(2/9)m-v$ by $t^2(e^t-1)^2$ is, for $j\ge4$,
\[
 (2/9)j(2^{j-1}-j-1)-(2^j-2)+j(j-1).
\]
It is positive for $4\le j\le8$ by substitution and for $j\ge9$
by grouping the exponential terms. Lower coefficients vanish.
\end{proof}

\paragraph{Completion of the window proof.}
Take $n=C>1$ and a fixed log interval $[l,l+b]$ of positive width.
Normalize $g_i=(f_s(y_i)-f_s(e^l))/A$ with
$A=f_s(e^{l+b})-f_s(e^l)$, and $x_r=(r-1)/(n-1)$.
Then $a(g)=(n-1)\log y(g)$ satisfies
$0<a'(g)=(n-1)Ay(g)^s\le3$ by hypothesis.
Use fixed endpoints during differentiation. Up to a constant
$Q_s=A(\sum_i g_i+(n-1)F)$.
For the tagged $g_i$, the conditional mean $T(x)$ from Lemma~\ref{move}
has every downward secant bounded in magnitude by
$1+d(1)=529/360$, by integrating the upper derivative of the
minor and retaining the nonnegative direct slope. Consequently
\[
 \frac{\partial_{g_i} Q_s}{A}
 \ge \E R-3\frac{529}{360}\frac{\Var R}{n-1}
 \ge \frac{11}{540}\E R>0 .
\]
Here the covariance with $x_R$ uses the independent-copy formula
and Lemma~\ref{variance}. At zero width the covariance vanishes. For $C=1$ the conditional derivative is $y_i^{-s}$ for every $s\ge0$.
This proves the third part and completes Theorem~\ref{main}.

\section{A sharp obstruction beyond one}
\begin{proposition}
For every fixed $s>1$ the conditional inequality fails at capacity three.
\end{proposition}
\begin{proof}
Take strengths $(\epsilon,1,3)$ and tag the last item.
Write $L$ for the first rank and $R$ for the last item's rank.
The masses for $L=1,2,3$ are respectively
$36\epsilon,30\epsilon^2,12\epsilon^3$.
The first two conditional means of $R$ are $11/4$ and $29/10$.
Thus $\Cov(R,L)=\epsilon/8+O(\epsilon^2)$.
Only the first item's score is unbounded, giving
\[
 \left.\partial_{\log z}Q_s(\epsilon,1,z)\right|_{z=3}
 =-\frac{\epsilon^{1-s}}{8s}(1+O(\epsilon))+O(1).
\]
This is negative for sufficiently small $\epsilon$. The failure
concerns the conditional comparison, not the sign of the hit derivative.
\end{proof}

\paragraph{Remaining question.}
The counterexample varies the tag alone. A simultaneous change along a power path also varies the other strengths and the request probabilities. Indeed the three-level theorem gives a positive hit derivative even for catalogues with the three displayed strengths and arbitrary positive multiplicities when $C<N$. For general catalogues, the range $0\le s\le1$ beyond capacity ten remains open outside the sufficient conditions proved here. None of these path comparisons gives a derivative sign for an arbitrary individual log gap.

\section*{Acknowledgments and disclosure}
Christopher D. Long directed the research. OpenAI ChatGPT and Codex assisted with mathematical arguments, literature searches, drafting, adversarial review and computational checks. The text is primarily AI-generated. Human understanding covers the statements and results. The proofs have not been independently verified by a human or formalized.
Contact: \href{mailto:galizur@gmail.com}{\texttt{galizur@gmail.com}}.

\begingroup
\small\raggedright

\endgroup
\end{document}